\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage[a4paper,margin=24mm]{geometry}
\usepackage{booktabs}
\usepackage{cite}
\usepackage{fancyvrb}
\usepackage{microtype}
\usepackage{xurl}
\usepackage{xcolor}
\colorlet{linkblue}{blue!50!black}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}

\hypersetup{
  pdftitle={Simulation of Arbitrary Finite Combinational Logic Circuits by 3n+1 Collatz Orbits via Integer-Affine Input Encoding},
  pdfauthor={Koji KIKUCHI}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\title{Simulation of Arbitrary Finite Combinational Logic Circuits by \texorpdfstring{$3n+1$}{3n+1} Collatz Orbits via Integer-Affine Input Encoding\thanks{\copyright~2027 Koji KIKUCHI. This manuscript is licensed under the Creative Commons Attribution 4.0 International License (CC BY 4.0), \url{https://creativecommons.org/licenses/by/4.0/}.}}
\author{\textbf{Author and corresponding author}: Koji KIKUCHI\\
(Independent researcher)\\[0.25em]
\small \textbf{Contact}: \href{mailto:cozyupk2025@gmail.com}{\nolinkurl{cozyupk2025@gmail.com}}\\
\small \textbf{ORCID}: \url{https://orcid.org/0009-0009-3481-556X}}
\date{Version 1, January 4, 2027 (canonical English version).\thanks{\href{https://github.com/cozyupk/collatz-circuits/blob/v1.0/110_gates_r1/paper_collatz_circuits.ja.md}{Japanese reference translation}. \url{https://github.com/cozyupk/collatz-circuits/blob/v1.0/110_gates_r1/paper_collatz_circuits.ja.md}.}}
\begin{document}
\maketitle
\begin{abstract}

We show that arbitrary finite combinational logic circuits can be simulated by positive-integer orbits of the ordinary $3n+1$ Collatz map. From the circuit description, we construct an initial value given by an integer-affine expression in the input bits with nonnegative coefficients. A single orbit is taken for each input, and the Boolean value at every vertex of the circuit can be read from the parity of an integer at an input-independent time. For NAND circuits, the orbit under the shortcut Collatz map realizes the merging of both inputs, the retention of one input, and the duplication and fan-out of a signal. The transfer of Boolean values along each wire can also be observed. The general construction may recompute subcircuits to obtain values needed at distant gates. Once the orbit begins, computation proceeds solely by iterating the Collatz map, without external selection of operations or modification of the state.

The construction uses Barrington's width-five even-permutation branching programs. For a program of length $\ell$, each instruction uses 950 shortcut steps, including 560 odd steps (steps applied to an odd integer). The five states can be decoded from residues at instruction boundaries. The boundary times are input-independent under the ordinary map as well. Two 95-step permutation certificates can be reconstructed by a low-order bit-lifting search over short intervals. The output of any finite NAND circuit of depth $d$ can be read in at most $950\cdot4^d$ shortcut steps, and all vertices and wires of a circuit with $n$ inputs and $s$ gates can be handled in $O((n+s)4^d)$ shortcut steps. In the general construction, the upper bounds on both the number of steps and the bit length of the initial value are exponential in depth. For a four-input, four-gate example, we also give a 55-step orbit that realizes fan-out and merging without recomputing intermediate values.

As a consequence of the branching-program realization and the congruence-based construction of initial values, we show that bounded parity prediction is $\mathrm{NC}^1$-hard under uniform $\mathrm{TC}^0$ many-one reductions. Given a positive integer $N$ in binary and a step count $t\le|\operatorname{bin}(N)|$ in unary, the problem asks for the parity of $T^t(N)$ under the shortcut map $T$. The decision problem itself belongs to $\mathrm P$. The reduction is from a fixed regular language whose transition monoid is the alternating group $A_5$. We establish the hardness of this language directly by uniform projections and establish the uniformity of the integer arithmetic required to compute the initial value.

\end{abstract}
\section{Introduction}\label{sec:1}

The author was inspired in part by William Poundstone's book \emph{The Recursive Universe} \cite{ref14} and its account of Conway's Game of Life, introduced publicly by Gardner \cite{ref15}. By repeatedly applying a single fixed local rule to suitable initial configurations, Life can realize logic gates and, ultimately, a universal computer \cite[Chapter~25]{ref16}. Conway also showed that generalized Collatz maps can simulate computation \cite{ref9}.

Life's encoding of computation in initial configurations motivates an analogous question for the ordinary Collatz map. Can the computation of any finite combinational logic circuit be simulated solely by iterating the fixed $3n+1$ map, with the circuit and its input encoded in the initial integer? Our main result (Theorem 1) constructs one positive-integer orbit per input such that the Boolean value at each vertex of the circuit can be read from parity at a designated time along the orbit. Under the shortcut map, the construction brings both inputs of a gate together, evaluates the destination gate, and retains the original value. Under the ordinary Collatz map, the readout time for each vertex can likewise be fixed independently of the input. The construction concerns finite computations of predetermined length, with upper bounds on the number of steps and the bit length of the initial value that depend exponentially on circuit depth (Sections 8.1 and 8.3).

The proof converts a sequence of width-five permutation instructions into fixed-length iteration intervals and incorporates them into a single initial value by means of congruences (Theorem 2). The fixed-length intervals and composition of congruences in Theorem 2 also yield a reduction to the bounded parity prediction problem, whose computational hardness is established in Theorem 3. The instruction sequence and readout times are determined before initialization. Execution consists entirely of iterating the Collatz map.

\subsection{Prescribing finite parity sequences and restricting the initial value}\label{sec:1.1}

By the results of Terras \cite{ref1} and Everett \cite{ref2} (Lagarias \cite[Theorem~B]{ref3}), a parity sequence of length $m$,

\[
\bigl(z\bmod2,\ T(z)\bmod2,\ldots,T^{m-1}(z)\bmod2\bigr)
\]

is in one-to-one correspondence with $z\bmod 2^m$. Thus, if the only requirement is to read the values of all vertices of a finite circuit from parity at prescribed times, one can compute all vertex values separately for each input, choose the desired parity sequence, and take the corresponding initial value.

Our encoding requires that, for all inputs $x\in\{0,1\}^n$ to the same circuit or branching program, the initial value be given by

\[
N(x)=A_0+\sum_{i=1}^n A_i x_i,\qquad A_0>0,\quad A_i\ge0
\]

with common integer coefficients. The coefficients are constructed solely from the circuit or program description. The readout times for logical states are also common to all inputs. In addition, we decode five states at permutation instruction boundaries and, for NAND circuits, bring the two inputs of each gate together in the two low-order bits of an integer on the orbit.

By Corollary 2, the readouts depend only on $N(x)\bmod 2^M$ in Theorem 1 and $N(x)\bmod 2^{M+3}$ in Theorem 2; the affine encoding requirement above asks that each input's residue class contain a representative given by one common integer-affine expression.

Here, ``affine'' refers to integer arithmetic. For example, for $a,b\in\{0,1\}$, the expression $N=2+a+b$ is integer-affine, but its parity is $a\mathbin{\mathrm{XOR}}b$, and the parity of $T(N)$ is $a\uparrow b$. Nonlinearity arising from carries in addition can thus appear in the bit representation of the initial value. Sections 7 and 8 analyze the complexity, including that of the encoding.

\subsection{Related work}\label{sec:1.2}

\textbf{Permutation branching programs.} Barrington \cite{ref4} showed that fan-in-two Boolean circuits of logarithmic depth can be realized by polynomial-length width-five branching programs. His construction can use elements of the alternating group $A_5$. Barrington, Immerman, and Straubing \cite{ref5} established the uniform relationship between word products in nonsolvable groups and $\mathrm{NC}^1$. We embed this algebraic computation into the fixed Collatz map.

\textbf{Prediction of the Collatz map.} St\'erin and Woods \cite[Definition~22 and Theorem~24]{ref7} showed that prediction of cell states in a bounded region of a quasi-cellular automaton (CQCA) determined by ternary input belongs to $\mathrm P$ and is outside $\mathrm{AC}^0$. Prediction of the upper rectangle moreover belongs to $\mathrm{NC}^1$ (Theorem 28). Tighter upper and lower bounds for prediction of the lower rectangle are identified as open problems (Open Problem 3.1). Our prediction problem takes a binary-encoded initial integer and an iteration count as input and asks for the parity at the designated time. Their $\mathrm{AC}^0$ lower bound holds unconditionally. Our Theorem 3 establishes $\mathrm{NC}^1$-hardness under uniform $\mathrm{TC}^0$ many-one reductions, so $\mathcal P_T\in\mathrm{TC}^0$ implies $\mathrm{NC}^1=\mathrm{TC}^0$. The input representations and prediction tasks differ, so neither result directly subsumes the other.

\textbf{Circuits using Collatz tiles.} Cook, St\'erin, and Woods \cite[Theorem~2]{ref8} realized arbitrary Boolean circuits by growing a Collatz tile set on a maze-like seed structure. Section 1.2 of their paper discusses the possibility that prediction for connected seeds belongs to $\mathrm{NL}$ and poses the problem of establishing $\mathrm P$-hardness for natural-number seeds corresponding to actual Collatz iterations. We construct orbits with positive integers themselves as initial values and obtain $\mathrm{NC}^1$-hardness under the reductions specified in Theorem 3. Their $\mathrm P$-hardness question remains open.

\textbf{Generalized Collatz maps.} Conway \cite{ref9} established the simulation of computation and undecidability of reachability for generalized maps, and Kurtz and Simon \cite{ref10} established $\Pi^0_2$-completeness of the global reachability problem. Li \cite{ref18} showed that predicting the parity of a one-dimensional generalized Collatz map at a unary time is $\mathrm P$-complete under logspace many-one reductions when the map is part of the input. Hardness holds even for maps with four residue classes and the same slopes as the shortcut map, in which one odd addend varies with the instance; hardness for a single fixed map is not established there. Here the rules of iteration are fixed to the ordinary Collatz map and its shortcut version. The program description and input are used to construct the initial integer. For the fixed shortcut map we obtain $\mathrm{NC}^1$-hardness (Theorem 3), and whether $\mathcal P_T$ is $\mathrm P$-hard remains open (Section 8.3).

\section{Main results}\label{sec:2}

Let the shortcut Collatz map $T$ and the ordinary Collatz map $C$ on positive integers be defined, respectively, by

\[
T(z)=
\begin{cases}
z/2 & z\equiv0\pmod2,\\
(3z+1)/2 & z\equiv1\pmod2,
\end{cases}
\qquad
C(z)=
\begin{cases}
z/2 & z\equiv0\pmod2,\\
3z+1 & z\equiv1\pmod2
\end{cases}
\]

The number of steps refers to the number of applications of the map. For a positive integer $N$, $\operatorname{bin}(N)$ denotes its binary representation without leading zeros, and $|\operatorname{bin}(N)|$ denotes its bit length.

\subsection{Simulation of arbitrary finite combinational logic circuits}\label{sec:2.1}

Consider a finite directed acyclic circuit consisting of $n\ge1$ input vertices and $s\ge0$ NAND gates. Each gate has two ordered input terminals, and the same vertex may be connected to both terminals. Write $F_v(x)$ for the value at each vertex $v$ and $d_v$ for its depth. An input vertex has depth 0, and a gate has depth 1 plus the maximum depth of its two input vertices. The circuit depth $d$ is the maximum depth of all vertices. Write NAND as $b\uparrow c=1-bc$.

\begin{theorem}[Readout of all vertices and simulation of wiring]\label{theorem:1}
For every finite NAND circuit, one can construct, from the circuit description, integers $A_0>0,\ A_i\ge0$, readout times $t_v$ for all vertices, and a total step count $M$. For $N(x)=A_0+\sum_i A_i x_i$, the following hold for every input $x$.

\begin{enumerate}
\item At every vertex $v$, $T^{t_v}(N(x))\bmod2=F_v(x)$. If the two input values of gate $v$ are $b,c$, then $T^{t_v-8}(N(x))\bmod4$ is either $2b+c$ or $2c+b$, and $F_v(x)$ is obtained eight steps later.
\item Let $u$ be the vertex connected to an input terminal of gate $v$, and let $w$ be its other input vertex. For each wire, there exist a time $\tau$ and $\delta\in\{8,13\}$ determined by the circuit description, such that

\[
   T^\tau(N(x))\bmod4=2F_u(x)+F_w(x),\qquad
   T^{\tau+\delta}(N(x))\bmod2=F_v(x)
\]

If $\delta=13$, then $T^{\tau+17}(N(x))\bmod2=F_u(x)$, so the original value can be passed to a subsequent interval. The case $\delta=8$ is used when the result is passed to the immediately following vertex. A single wire observation may be used for both terminals when they carry the same signal. The same step bound holds if $\delta=13$ is required for every wire.
\item $M=O((n+s)4^d)$, and $2^M\le N(x)<(n+2)2^M$. All $t_v$ and wire observation times are less than $M$.

\end{enumerate}
Under the ordinary Collatz map, there is also a fixed readout time $t'_v$ for each vertex, with $C^{t'_v}(N(x))=T^{t_v}(N(x))$.

\end{theorem}
In this paper, circuit simulation means reproducing the Boolean values at each vertex and their transfer along each wire of a NAND circuit on an orbit, according to conditions 1--3 of Theorem 1, using an integer-affine initial value and readout times determined from the circuit description. The wiring construction can evaluate NAND at successive destinations while retaining the value of a source vertex. The general construction may recompute subcircuits when the value of a distant gate is needed. Section 9 gives an example in which intermediate gates need not be recomputed when fan-out is followed by merging.

NAND is functionally complete. Negation is given by $b\uparrow b$, conjunction by $(b\uparrow c)\uparrow(b\uparrow c)$, disjunction by $(b\uparrow b)\uparrow(c\uparrow c)$, the constant 1 by $b\uparrow(b\uparrow b)$, and the constant 0 by its negation. A constant circuit with no inputs can be given one fixed input.

By replacing each gate of an arbitrary finite combinational logic circuit with a finite NAND subcircuit and selecting a vertex corresponding to the output of the original gate, Theorem 1 allows the Boolean value of every vertex of the original circuit to be read from parity at a fixed time on the ordinary Collatz orbit. The bounds on the number of steps and the bit length of the initial value use the size and depth of the circuit after conversion to NAND.

\subsection{Realization of even-permutation branching programs underlying the simulation}\label{sec:2.2}

Let the state set be $\Lambda=\{0,1,2,3,4\}$, with offsets

\[
(S_0,S_1,S_2,S_3,S_4)=(0,1,3,4,6)
\]

Define a width-five even-permutation branching program with $n\ge1$ inputs and length $\ell\ge1$ by a sequence of instructions $(j_k,U_k,V_k)_{k=1}^{\ell}$. Let $1\le j_k\le n$ and $U_k,V_k\in A_5$. Instruction $k$ applies $U_k$ to the current state if $x_{j_k}=0$, and $V_k$ if the bit is 1. For input $x$ and initial state $i_0\in\Lambda$, write $i_k(x)$ for the state at the end of instruction $k$.

\begin{theorem}[Realization of fixed-length even-permutation instruction sequences]\label{theorem:2}
From any such branching program and initial state, one can construct integers $A_0>0,\ A_i\ge0$. Let $N(x)=A_0+\sum_i A_i x_i$ and $M=950\ell$. For every input $x\in\{0,1\}^n$ and $0\le k\le\ell$,

\[
T^{950k}(N(x))\equiv6+S_{i_k(x)}\pmod8
\]

holds. Each 950-step interval corresponding to an instruction has exactly 560 odd steps. Consequently, under the ordinary Collatz map,

\[
C^{1510k}(N(x))=T^{950k}(N(x))
\]

holds as well. The bit length of the initial value is $M+O(\log(n+2))$, and all readouts for a given input take place along the same orbit.

\end{theorem}
Since the five residues on the right-hand side are distinct, the state can be uniquely decoded from the three low-order bits of the integer at time $950k$. The same decoding rule applies to the final state.

\begin{corollary}[Computation of a designated output]\label{corollary:1}
For any designated vertex $v$, one can construct, from the circuit description, an integer-affine encoding $N(x)>0$ with nonnegative coefficients and a readout time $t\le950\cdot4^{d_v}$ such that $T^t(N(x))\bmod2=F_v(x)$ for all inputs. The required bit length of the initial value is $t+O(\log(n+2))$. The corresponding time under the ordinary map can also be fixed.

\end{corollary}
\begin{corollary}[Residue classes of initial values]\label{corollary:2}
For the encodings and times constructed in Theorems 1 and 2 and Corollary 1, the following hold.

(a) In Theorem 1, let $N'$ be any positive integer with $N'\equiv N(x)\pmod{2^M}$. Conditions 1 and 2 hold with $N'$ in place of $N(x)$, at the same times $t_v,\tau$ and with the same $\delta$. Under the ordinary map, $C^{t'_v}(N')=T^{t_v}(N')$ at the same times $t'_v$. In particular, distinct inputs $x\ne y$ give distinct residue classes: $N(x)\not\equiv N(y)\pmod{2^M}$.

(b) In Theorem 2, let $M=950\ell$ and let $N'$ be any positive integer with $N'\equiv N(x)\pmod{2^{M+3}}$. For every $0\le k\le\ell$,

\[
T^{950k}(N')\equiv6+S_{i_k(x)}\pmod8,\qquad
C^{1510k}(N')=T^{950k}(N')
\]

and the first $950k$ shortcut steps contain exactly $560k$ odd steps. For boundaries $k<\ell$, congruence modulo $2^M$ suffices. For any positive integer $N'$ with $N'\equiv N(x)\pmod{2^M}$, the readout modulo 8 at $k=\ell$ holds if and only if $N'\equiv N(x)\pmod{2^{M+3}}$.

(c) In Corollary 1, let $t$ be the shortcut readout time and $t'$ the corresponding ordinary readout time. For any positive integer $N'$ with $N'\equiv N(x)\pmod{2^{t+1}}$, we have $T^t(N')\bmod2=F_v(x)$ and $C^{t'}(N')=T^t(N')$.

The initial-value bounds of the original constructions concern $N(x)$; the lower-bound argument for avoiding 1 in Section 6.4 applies to representatives $N'\ge2^M$ (with $M=t$ for Corollary 1).

\end{corollary}
\subsection{Complexity of bounded parity prediction derived from the realization of even-permutation branching programs}\label{sec:2.3}

The fixed-length permutation intervals and composition of congruences used in the construction of Theorem 2, together with Lemma 7 in Section 7.1, yield the following complexity consequence.

\begin{theorem}[$\mathrm{NC}^1$-hardness]\label{theorem:3}
The following language is $\mathrm{NC}^1$-hard under DLOGTIME-uniform $\mathrm{TC}^0$ many-one reductions and belongs to deterministic polynomial time.

\[
\mathcal P_T=
\left\{\operatorname{bin}(N)\#1^t:
N\ge1,\ 0\le t\le|\operatorname{bin}(N)|,\
T^t(N)\equiv1\pmod2\right\}.
\]

\end{theorem}
Here $\#$ denotes a separator, and $1^t$ is the unary representation of the step count. We include $t=0$ and reject inputs that do not satisfy the specified syntax or step bound. Throughout this paper, the uniform versions of $\mathrm{NC}^1,\mathrm{TC}^0,\mathrm{AC}^0$ use DLOGTIME uniformity \cite{ref5,ref6}. In the reduction in Section 7, the number of steps and the bit length of the initial integer are linear in the input length.

\section{Five states on an orbit and fixed-length permutations}\label{sec:3}

\subsection{Iteration independent of high-order bits}\label{sec:3.1}

The following property is based on the relationship between parity sequences and residues \cite{ref1,ref2,ref3}.

\begin{lemma}\label{lemma:1}
Let $k$ be the number of odd steps among the first $m$ steps starting from a positive integer $w$, where a step is odd if the integer before the step is odd. For every nonnegative integer $u$,

\[
T^m(2^m u+w)=3^k u+T^m(w).
\]

\end{lemma}
\begin{proof}
After $j$ steps the difference is $2^{m-j}3^{k_j}u$, where $k_j$ is the number of odd steps in the first $j$ steps. If $j<m$, the difference is even, so the same branch is applied to both integers. The equality therefore follows by induction. Moreover, for $j<m$, the intermediate parities are independent of $u$.
\end{proof}

\subsection{Encoding five states and realizing permutations}\label{sec:3.2}

We use the offsets $S_i$ for the five states defined in Section 2.2. If the integer at the beginning of an interval is $z+S_i$, the current state is $i$. The quantity $z$ denotes the common component for explanatory purposes. It is not a separate variable maintained at execution time.

The following table gives pairs of constants realizing two permutations $P,Q$. Permutations are represented by the images of the labels $0,1,2,3,4$ in that order.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrl}
\toprule
Permutation & $r$ & $c$ & Images \\
\midrule
$P$ & 3751380035470870901879036414 & 49560050362049112403707196 & $[1,4,3,0,2]$ \\
$Q$ & 1688609436363805058003720702 & 22308475258896858908152258 & $[2,0,1,3,4]$ \\
\bottomrule
\end{tabular}
\end{center}

\begin{lemma}\label{lemma:2}
For each triple $(r,c,f)$ in the table, every nonnegative integer $u$, and every label $i\in\{0,1,2,3,4\}$,

\begin{equation*}
T^{95}(2^{95}u+r+S_i)=3^{56}u+c+S_{f(i)}
\tag{1}
\end{equation*}

holds. Each 95-step interval has 56 odd steps.

\end{lemma}
\begin{proof}
Both values of $r$ in the table satisfy $0<r<2^{95}$ and $r\equiv6\pmod8$. For each $r$, applying $T$ 95 times to $r+S_i$ and subtracting $c$ yields, in order,

\[
P:\ (1,6,4,0,3),\qquad Q:\ (3,0,1,4,6).
\]

All ten cases have 56 odd steps. This finite verification can be performed using the following pseudocode.

\begin{Verbatim}[fontsize=\small]
for (r,c,f) in [P,Q]:
    for i in [0,1,2,3,4]:
        z = r + S[i]
        k = 0
        repeat 95 times:
            k = k + (z mod 2)
            z = T(z)
        assert k == 56 and z == c + S[f[i]]
\end{Verbatim}

Equation (1) follows from Lemma 1.
\end{proof}

After executing each permutation, the common component is independent of the initial label. Thus, the congruence condition for the next interval can be specified uniformly for all labels.

\subsection{Short-interval search and reconstruction of certificates}\label{sec:3.3}

Examining the existing certificates in Section 3.2 shows that in both cases the five odd-step counts agree at times $0,24,47,71,95$, and each interval has 14 odd steps. At these boundaries, subtracting the minimum of the five integers yields offsets between 0 and 13. This observation motivates the choice of interval lengths $(24,23,24,24)$, a common odd-step count of 14 in each interval, and a maximum span of 13 for the offsets at the boundaries. The first interval is additionally required to satisfy $r\equiv6\pmod8$.

\textbf{Lifting low-order bits.} In each short interval, let $s=(s_0,\ldots,s_4)$ be the ordered tuple of five input offsets. Let $r_j$ denote the $j$ low-order bits of the starting constant. For every nonnegative integer $u$, represent the five orbits in the form

\[
T^j(2^j u+r_j+s_i)=3^{h_i}u+y_i
\]

At the start, $r_0=0,\ h_i=0,\ y_i=s_i$. Setting $u=b+2v$ ($b=0,1$) to fix the next bit gives the next state as

\[
r_{j+1}=r_j+2^j b,\quad
x_i=y_i+b3^{h_i},\quad
h'_i=h_i+(x_i\bmod2),\quad
y'_i=T(x_i)
\]

During the search, the formula for the even case is applied formally to 0. Starting constants retained by the search are required to be positive integers.

For an interval of length $m$, a branch can be pruned if either of the following conditions holds.

\begin{itemize}
\item If $h_i>14$ or $h_i+(m-j)<14$ for some $i$, the requirement of 14 odd steps in all $m$ steps cannot be met.
\item If the pairs $(y_i,h_i)$ coincide for two labels, their orbits will merge regardless of the choice of remaining high-order bits, precluding distinct terminal states.

\end{itemize}
At the endpoint $j=m$, retain those satisfying $r_m>0$, all $h_i=14$, and $\max_i y_i-\min_i y_i\le13$. Setting $c=\min_i y_i$ and the next offsets $s'_i=y_i-c$ gives

\[
T^m(2^m u+r_m+s_i)=3^{14}u+c+s'_i
\]

The search for the next short interval starts from this ordered tuple of offsets $s'$.

\textbf{Concatenation of four intervals.} Starting with offsets $S$ and applying the above search in succession gives the following numbers of retained interval sequences.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{rr}
\toprule
Cumulative steps & Number of interval sequences satisfying the conditions \\
\midrule
24 & 1 \\
47 & 4 \\
71 & 19 \\
95 & 76 \\
\bottomrule
\end{tabular}
\end{center}

Finally, select interval sequences for which the set of offsets is equal to $\{S_i:i\in\Lambda\}$ and the induced permutation is even. Composing the $r,c$ obtained in the short intervals using the congruences in Section 6.1, and taking the least nonnegative residue modulo $2^{95}$ as the starting constant, yields the following four certificates.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{rrl}
\toprule
$r$ & $c$ & Permutation \\
\midrule
1688609436363805058003720702 & 22308475258896858908152258 & $[2,0,1,3,4]$ \\
3751380035470870901879036414 & 49560050362049112403707196 & $[1,4,3,0,2]$ \\
20334326266033765983786457598 & 268639867007363017895692657 & $[2,4,0,3,1]$ \\
24682652645895568696222243326 & 326086266022899657354002146 & $[4,3,1,0,2]$ \\
\bottomrule
\end{tabular}
\end{center}

Among pairs ordered by increasing $r$, the first pair satisfying the condition $W_{10}=A_5$ in Section 4.1 gives $Q,P$ in Section 3.2. Thus, both existing 95-step certificates, including their numerical constants, can be reconstructed.

The search function is included in the accompanying code. Although the interval lengths, odd-step count, maximum span, and initial residue condition are based on observations at the boundaries of existing certificates, the search is given neither the existing $r,c$, the permutation images, nor the intermediate offsets. This reconstruction procedure was executed and verified during revision. The search history of the original discovery is unavailable in the accompanying materials.

\section{Evaluation of subcircuits by width-five branching programs}\label{sec:4}

Throughout the remainder of the paper, the product of permutations $UV$ is executed from left to right and denotes $V\circ U$. Square brackets represent lists of images, and parentheses denote cycles.

\subsection{Fixed-length permutation instruction sequences}\label{sec:4.1}

\begin{lemma}\label{lemma:3}
Any even permutation can be realized by a sequence of ten permutation intervals of the form (1), comprising 950 steps with 560 odd steps.

\end{lemma}
\begin{proof}
Compute $W_0=\{\mathrm{id}\}$ and $W_{j+1}=\{wP,wQ\mid w\in W_j\}$. The cardinalities after removing duplicates are

\[
1,\ 2,\ 4,\ 8,\ 14,\ 20,\ 28,\ 38,\ 48,\ 55,\ 60
\]

These cardinalities can be verified directly using the recurrence above. Since both $P,Q$ are even and there are $5!/2=60$ even permutations of five symbols, $W_{10}=A_5$. Hence every even permutation can be realized in exactly 950 steps with 560 odd steps.
\end{proof}

We can also construct an instruction that executes $U$ when an input bit $x_j$ is 0 and $V$ when it is 1. Align the two length-ten words corresponding to $U,V$ and set the constants at each position to $r=r_0+(r_1-r_0)x_j$ and $c=c_0+(c_1-c_0)x_j$. Each is an affine expression in one input bit. If $U=V$, the instruction is unconditional. All instructions are incorporated into the initial value before execution.

\subsection{Inductive construction for NAND circuits}\label{sec:4.2}

We use Barrington's width-five branching program construction \cite{ref4}. The relevant part is proved below.

\begin{lemma}\label{lemma:4}
For any subcircuit $F$ and any five-cycle $\sigma$, there exists an instruction sequence $B(F,\sigma)$ that executes the identity permutation when $F=0$ and $\sigma$ when $F=1$. The initial label can be arbitrary.

\end{lemma}
\begin{proof}
Proceed by induction on circuit depth.

\begin{itemize}
\item If $F=x_j$, a single instruction that switches between $\mathrm{id}$ and $\sigma$ according to $x_j$ suffices.
\item If $F=U\uparrow V$, choose five-cycles $\alpha,\beta$ such that $\alpha\beta\alpha^{-1}\beta^{-1}=\sigma^{-1}$. Indeed, the commutator of $\alpha=[1,2,3,4,0],\ \beta=[1,3,0,4,2]$ is $[4,3,1,0,2]$, a five-cycle. Any five-cycle can be obtained by simultaneously relabeling the five symbols.

\end{itemize}
At the inductive step, set $L=B(U,\alpha),\ R=B(V,\beta)$ and execute $L R L^{-1}R^{-1}\sigma$ in that order. An inverse instruction sequence is a new forward sequence obtained by reversing the order and replacing each permutation with its inverse. All Collatz iterations proceed forward.

Only when $U=V=1$ does the sequence immediately preceding the final $\sigma$ yield $\sigma^{-1}$, so the entire product is the identity. In every other case, either $L$ or $R$ is the identity, and the entire product is $\sigma$. This completes the induction.
\end{proof}

The final fixed permutation can be composed with both alternatives of the preceding instruction. A subcircuit of depth $d$ therefore requires at most $4^d$ instructions. Starting from label 0 and executing $B(F,(0\,1\,2\,3\,4))$ gives the terminal label $F(x)$.

Corollary 1 follows from Lemma 4 and Theorem 2. The next section additionally places the values of two subcircuits in the two low-order bits of an integer on the orbit and computes their NAND.

\section{Merging, duplication, and retention of Boolean values}\label{sec:5}

\subsection{Merging two Boolean values}\label{sec:5.1}

Suppose that the label $b\in\{0,1\}$ is being retained. This is the result of the first subcircuit. Execute the following two operations.

\begin{enumerate}
\item Execute the fixed permutation $(1\,4\,2)$. This sends 0 to 0 when $b=0$, and 1 to 4 when $b=1$.
\item For the second subcircuit $G$, execute $B(G,(0\,1\,4\,2\,3))$. Let $c=G(x)$.

\end{enumerate}
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{rrrrr}
\toprule
$b$ & $c$ & Terminal label & Integer offset $W$ & $W\bmod4$ \\
\midrule
0 & 0 & 0 & 0 & 0 \\
0 & 1 & 1 & 1 & 1 \\
1 & 0 & 4 & 6 & 2 \\
1 & 1 & 2 & 3 & 3 \\
\bottomrule
\end{tabular}
\end{center}

Thus $W\bmod4=2b+c$. Both types of intervals used next have $r$ divisible by 4, so the two inputs are brought together in the two low-order bits of the actual integer. For the same signal fed to both terminals, the fixed permutation $(1\,2\,3)$ alone produces $0\to0,\ 1\to2$, giving offsets $0,3$.

\subsection{NAND evaluation and input retention}\label{sec:5.2}

\begin{lemma}\label{lemma:5}
Let $W$ be one of the offsets $0,1,6,3$ corresponding to $(b,c)$ in the table in Section 5.1. For every nonnegative integer $u$, the following two equations hold.

\begin{equation*}
\begin{aligned}
T^8(256u+148+W)&=27u+16+(1-bc),\\
T^{17}(2^{17}u+43012+W)&=2187u+718+b.
\end{aligned}
\tag{2}
\end{equation*}

\end{lemma}
\begin{proof}
The verification results for $u=0$ are shown below.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{rrrrr}
\toprule
$W$ & \shortstack[l]{Step 7 of the\\8-step version} & Step 8 & \shortstack[l]{Step 13 of the\\17-step version} & Step 17 \\
\midrule
0 & 11 & 17 & 3829 & 718 \\
1 & 11 & 17 & 3829 & 718 \\
6 & 11 & 17 & 1277 & 719 \\
3 & 32 & 16 & 1276 & 719 \\
\bottomrule
\end{tabular}
\end{center}

In every row, the numbers of odd steps are three and seven, respectively. Equation (2) follows from Lemma 1. Moreover, the difference at step 13 in the 17-step version is a multiple of $2^4$, so the parities at step 13 in the table hold for every $u$.
\end{proof}

In the 8-step version, the resulting label is $b\uparrow c$. In the 17-step version, parity at the intermediate step 13 is $b\uparrow c$, and the label $b$ is restored at the end. NAND operations with further partners can subsequently be repeated any finite number of times. The result at step 13 can be observed, but by step 17 only $b$ remains. If that result is needed later, it is recomputed.

\subsection{Construction of the instruction sequence for the entire circuit}\label{sec:5.3}

Start from label 0. When a value is no longer needed, use

\[
T^3(8u+4+b)=3u+2\qquad (b=0,1)
\]

to return to label 0 with one odd step. Indeed, $T^3(4)=T^3(5)=2$, both with one odd step, so Lemma 1 applies. These are three steps within the same orbit.

Number the vertices $0,\ldots,n+s-1$ in topological order, with input vertices numbered $0,\ldots,n-1$. For each vertex $v$, let $E(v)$ be the set of gates having $v$ as an input. If both inputs of the same gate are $v$, include that gate in $E(v)$ only once. For $g\in E(v)$, let $w(v,g)$ denote the other input vertex.

Use the following three operations to construct the instruction sequence.

\begin{itemize}
\item \textbf{$\operatorname{Load}(v)$.} Execute $B(F_v,(0\,1\,2\,3\,4))$ on label 0 to obtain $F_v(x)\in\{0,1\}$.
\item \textbf{$\operatorname{Combine}(v,w,g,\mathrm{keep})$.} When the label is $F_v(x)$, merge $F_w(x)$ into it as in Section 5.1. If $v=w$, use the duplication of the same signal. Next, execute the 17-step version if $\mathrm{keep}$ is true and the 8-step version otherwise. Record the starting time of the NAND interval.
\item \textbf{Reset.} Return to label 0 using the three-step interval.

\end{itemize}
Start at label 0 and time 0. Process vertices $v=0,\ldots,n+s-1$ in order, appending instructions to the sequence as follows. Update the time by summing the lengths of the appended intervals.

\begin{enumerate}
\item If $F_v(x)$ was passed from the preceding vertex, use that label. Otherwise, if the vertex is an input, execute $\operatorname{Load}(v)$. If the vertex is a gate with input vertices $u,w$, execute $\operatorname{Load}(u)$ followed by $\operatorname{Combine}(u,w,v,\mathrm{false})$. Let the time reached be $t_v$.
\item For every $g\in E(v)$ with $g\ne v+1$, execute $\operatorname{Combine}(v,w(v,g),g,\mathrm{true})$ in order of gate number. Since $F_v(x)$ is restored after 17 steps, the same value can be passed to the next destination. The starting time of each 17-step version is the corresponding wire's $\tau$.
\item If $v+1\in E(v)$, execute $\operatorname{Combine}(v,w(v,v+1),v+1,\mathrm{false})$ last for that destination, passing the resulting $F_{v+1}(x)$ directly to the next vertex. Record the starting time of this 8-step version as the wire's $\tau$ as well. If there is no such destination, execute a reset.

\end{enumerate}
When direct transfer in Step 3 is unavailable, evaluate the next vertex in Step 1. Thus, simultaneous storage of arbitrarily many intermediate values is unnecessary. All construction operations are determined by the circuit description, and the default settings of the accompanying code implement this procedure.

If the 17-step version is required for each wire, process every gate in $E(v)$ in Step 2 and always reset in Step 3. For each gate, choose the end of the 8-step version in Step 1 as its representative readout time. The upper bound on the number of instructions has the same order in both cases.

\section{Composition of all intervals and proofs of Theorems 1 and 2}\label{sec:6}

\subsection{Congruence conditions and affine encoding}\label{sec:6.1}

We determine an initial value that permits the intervals constructed in Sections 3--5 to execute consecutively. Let $L$ be the number of intervals. For interval $j$ ($0\le j<L$), denote its length by $m_j$, its number of odd steps by $k_j$, and its constants by $r_j,c_j$. The quantities $m_j,k_j$ are independent of the inputs and states. The quantities $r_j,c_j$ are constants or integer-affine expressions in one input bit.

Let $z_j$ be the common component at an interval boundary after removing the state-dependent offset. The necessary relationship is

\begin{equation*}
z_j\equiv r_j\pmod{2^{m_j}},\qquad
z_{j+1}=3^{k_j}\frac{z_j-r_j}{2^{m_j}}+c_j.
\tag{3}
\end{equation*}

Compose the maps on the right-hand side over the rationals. Setting $M=\sum_j m_j,\ H=\sum_j k_j$ gives

\begin{equation*}
z_L=\frac{3^H z_0+K(x)}{2^M},\qquad
K(x)=K_0+\sum_{i=1}^n K_i x_i
\tag{4}
\end{equation*}

For a single interval, $K=2^m c-3^k r$. When the interval sequence $L_1$ is followed by $L_2$, we obtain $K=3^{H_{L_2}}K_{L_1}+2^{M_{L_1}}K_{L_2}$. Since all the coefficients are independent of the input, the composition remains integer-affine.

\begin{lemma}[Prescribing the terminal residue]\label{lemma:6}
Suppose that every interval in (3) satisfies $0<r_j<2^{m_j},\ c_j>0$ for all inputs. For any integer $p\ge0$ and $0\le\rho<2^p$, one can construct an integer-affine initial common component $z_0(x)$ with nonnegative coefficients such that all intervals execute consecutively and $z_L\equiv\rho\pmod{2^p}$. For $p=0$, there is no additional terminal condition.

\end{lemma}
\begin{proof}
Let $q=M+p$, and denote by $[v]_{2^q}$ the least nonnegative residue of $v$ modulo $2^q$. Since $3^H$ is odd, it has an inverse modulo the same modulus. Define the coefficients as

\begin{equation*}
\begin{aligned}
a_0&=2^q+\bigl[-3^{-H}(K_0-2^M\rho)\bigr]_{2^q},\\
a_i&=\bigl[-3^{-H}K_i\bigr]_{2^q}\qquad(1\le i\le n),\\
z_0(x)&=a_0+\sum_{i=1}^n a_i x_i
\end{aligned}
\tag{5}
\end{equation*}

where negative exponents denote inverses modulo $2^q$. Then $3^H z_0+K(x)\equiv2^M\rho\pmod{2^q}$ implies that $z_L$ in (4) is an integer satisfying $z_L\equiv\rho\pmod{2^p}$.

Computing the intermediate $z_j$ forward as rational numbers gives reduced denominators that are powers of two. Solving (3) backward from the terminal integer $z_L$ gives reduced denominators for the same $z_j$ that are powers of three. Therefore $z_j$ is an integer at every boundary. The integrality of the forward equation and the fact that $3^{k_j}$ is odd also imply the congruence at each boundary.

We have $z_0\ge2^q$. If a positive $z_j$ satisfies the congruence with $0<r_j<2^{m_j}$, then $(z_j-r_j)/2^{m_j}$ is a nonnegative integer, and hence $z_{j+1}>0$. Consequently, Lemma 1 and the corresponding interval identity can be applied at each interval, so the instruction sequence can be executed from the positive integer obtained by adding the offset of the chosen initial label to $z_0$. We have $2^q\le z_0<(n+2)2^q$.
\end{proof}

\subsection{Proofs of Theorem 2 and Corollary 1}\label{sec:6.2}

\begin{proof}[Proof of Theorem 2]
Convert the two alternatives of each branching program instruction into length-ten words over $P,Q$ by the method of Section 4.1. Concatenate the corresponding $10\ell$ intervals of 95 steps and set $M=950\ell,\ H=560\ell$. Each interval begins with a constant satisfying $r_j\equiv6\pmod8$.

Apply Lemma 6 with $p=3,\rho=6$ and take the initial value to be $N(x)=z_0(x)+S_{i_0}$. Each instruction boundary at time $950k$ ($0\le k<\ell$) is the beginning of the next 95-step interval, so (3) implies that the common component is $6\bmod8$. By Lemma 6, the common component at the terminal time is also $6\bmod8$. Thus the residue $6+S_{i_k(x)}\bmod8$ is obtained at every instruction boundary. The $S_i$ are distinct integers from 0 to 6, so decoding is unique.

The bit length of $N$ is $M+O(\log(n+2))$. Each odd shortcut step corresponds to 2 ordinary steps, and each even shortcut step to 1 ordinary step. Since each 950-step instruction has exactly 560 odd steps, instruction boundaries under the ordinary map occur at $1510k$, at which the integer values under the two maps coincide.
\end{proof}

\begin{proof}[Proof of Corollary 1]
By Lemma 4, choose a permutation instruction sequence of length $\ell\le4^{d_v}$ computing $F_v$ with terminal state 0 or 1. Applying Theorem 2 from initial state 0 gives the terminal residue $6+S_{F_v(x)}\bmod8$. Its parity agrees with $F_v(x)$. The readout time $t=950\ell$ satisfies the stated bound.
\end{proof}

\subsection{Proof of Theorem 1}\label{sec:6.3}

\begin{proof}
Apply Lemma 6 with $p=0,\rho=0$ to the instruction sequence specified in Section 5.3. Every interval starting constant $r_j$ is even. At a boundary with a subsequent interval, the parity of the integer corresponding to label 0 or 1 agrees with the corresponding Boolean value.

At the start of processing a vertex $v$, if no value has been passed from the preceding vertex, the label is 0. Loading or merging in Step 1 gives $F_v(x)$. If a value has been passed from the preceding vertex, the terminal value of the 8-step version represents $F_v(x)$. Hence induction along the topological order gives the correct value at the representative time $t_v$ of every vertex. For a gate vertex, the representative time is always the endpoint of the 8-step version, with both inputs appearing in the two low-order bits eight steps earlier.

For every wire in Step 2, Section 5.1 and Lemma 5 show that the two low-order bits at the starting time are $2F_v+F_w$, the parity 13 steps later is the value at the destination gate, and the label 17 steps later is $F_v$. The 8-step version likewise realizes merging and evaluation when a value is passed to the immediately following gate in Step 3. The same induction holds for the variant using the 17-step version for every wire. Because a reset is appended at the end, all representative times and wire observation times are less than $M$.

Each subcircuit requires at most $4^d$ permutation instructions. Loading and evaluation of vertices occur at most $n+s$ times, and merging at destinations occurs at most $2s$ times. Each merge uses at most $4^d+O(1)$ permutation instructions, including recomputation of the other subcircuit, and a constant-length NAND interval. Merging two identical signals requires only a fixed permutation and a NAND interval. Thus $M=O((n+s)4^d)$. Since the offset of initial label 0 is 0, the bound in Lemma 6 yields $2^M\le N<(n+2)2^M$.

Let $H_v$ be the sum of the odd-step counts of all intervals preceding the representative time $t_v$. Then for $t'_v=t_v+H_v$, we have $C^{t'_v}(N)=T^{t_v}(N)$. The quantity $H_v$ depends only on the circuit description. At the intermediate observation time of the 17-step version, the number of odd steps up to that point can depend on the input, so the fixed-time assertion for this observation concerns the shortcut map.
\end{proof}

\subsection{Computation before reaching 1}\label{sec:6.4}

From $T(z)\ge z/2$ and $N\ge2^M$, we have $T^j(N)\ge2^{M-j}>1$ for $0\le j<M$. Theorem 1 includes an interval after the last readout. The construction of the initial value in Theorem 2 additionally imposes a three-bit terminal condition, so 1 is not reached even at the final readout.

\subsection{Proof of Corollary 2}\label{sec:6.5}

\begin{proof}
In the proof of Lemma 1, for $0\le j\le m$ we have

\[
T^j(2^m u+w)=T^j(w)+2^{m-j}3^{k_j}u,
\]

where $k_j$, the number of odd steps among the first $j$ steps, is independent of the nonnegative integer $u$. For two positive integers $N,N'$ congruent modulo $2^m$, take the smaller as $w$ and write the larger as $2^m u+w$. Then

\[
T^j(N')\equiv T^j(N)\pmod{2^{m-j}}
\]

and the odd-step counts among the first $j$ steps agree. Thus any readout of $p$ low-order bits at time $j$ is preserved when $j+p\le m$. The corresponding ordinary-map time, given by $j$ plus the odd-step count, is also preserved.

(a) In Theorem 1, all parity readouts occur before $M$. Each readout modulo 4 occurs at $t_v-8$ or at $\tau$ and is at or before $M-9$, since $t_v<M$ and $\tau+\delta<M$ with $\delta\ge8$. Hence $m=M$ suffices for all specified readouts. The odd-step count $H_v$ through time $t_v$ is unchanged, so the ordinary-map identity holds at $t'_v=t_v+H_v$. If $x\ne y$, some input vertex has different values for $x$ and $y$. Its parity readout distinguishes $N(x)$ and $N(y)$, which therefore cannot be congruent modulo $2^M$.

(b) Take $m=M+3$. For every $0\le k\le\ell$, $950k+3\le m$, so the readout modulo 8 and the cumulative count $560k$ of odd steps are preserved. The ordinary-map time is $950k+560k=1510k$. If $k<\ell$, then $950k+3\le M$. For the last boundary at $k=\ell$, suppose $N'\equiv N(x)\pmod{2^M}$. Write the larger of $N(x)$ and $N'$ as the smaller plus $2^M u$, where $u$ is a nonnegative integer. By the argument above, the two initial values have the same odd-step count $560\ell$ through time $M$. Lemma 1 gives a difference of $3^{560\ell}u$ between their values at time $M$. Since $3^{560\ell}=9^{280\ell}\equiv1\pmod8$, the congruence $T^M(N')\equiv T^M(N(x))\pmod8$ holds if and only if $u\equiv0\pmod8$, or equivalently $N'\equiv N(x)\pmod{2^{M+3}}$. Theorem 2 gives the required residue for $N(x)$, proving the equivalence.

(c) Take $m=t+1$ and $j=t$. The parity and the odd-step count are preserved, so both readouts hold at the original times.

At the time horizon $m$ itself, Lemma 1 gives $T^m(N+2^m u)\equiv T^m(N)+u\pmod2$. In particular, the parity at time $m$ varies within a residue class modulo $2^m$. The argument of Section 6.4 gives $T^j(N')>1$ for $0\le j<M$ whenever $N'\ge2^M$. In (b), using $T(z)\ge3z/2$ at odd steps and $T(z)=z/2$ at even steps gives $T^M(N')\ge3^{560\ell}N'/2^M>1$ under the same lower bound.
\end{proof}

\section{Proof of \texorpdfstring{$\mathrm{NC}^1$}{NC1}-hardness}\label{sec:7}

\subsection{A fixed regular language over a binary alphabet}\label{sec:7.1}

Using the permutations $P,Q$ of Lemma 2, assign $P$ to the symbol 0 and $Q$ to the symbol 1. For a word $w\in\{0,1\}^*$ executed from left to right, let $i(w)$ denote the terminal state reached from initial state 0. Consider the following fixed regular language.

\[
\mathcal L_{P,Q}=\{w\in\{0,1\}^*:i(w)\in\{1,2\}\}.
\]

\begin{lemma}\label{lemma:7}
$\mathcal L_{P,Q}$ is $\mathrm{NC}^1$-complete under DLOGTIME-uniform projections (allowing negated literals). Consequently, it is also complete under DLOGTIME-uniform $\mathrm{AC}^0$ many-one reductions.

\end{lemma}
\begin{proof}
Let $L$ be an arbitrary DLOGTIME-uniform $\mathrm{NC}^1$ language. By the uniform version of Barrington's theorem \cite[Proposition~7.4 and its proof]{ref5}, there exists a polynomial-length width-five branching program for each input length $n$. The proof of Proposition 7.4 in BIS shows that the variable index and the two alternative permutations for each instruction can be computed in DLOGTIME from the input length and instruction index. Barrington's construction using commutators of five-cycles \cite{ref4}, employed there, uses elements of $A_5$ as in Lemma 4, with the product of the entire program equal to $\mathrm{id}$ on rejection and a fixed five-cycle $\sigma_0$ on acceptance. Since all five-cycles are conjugate in $S_5$, choose a fixed permutation $\pi\in S_5$ such that $\pi\sigma_0\pi^{-1}=(0\,1\,2\,3\,4)=\sigma$. Replacing each alternative $g$ of each instruction with $\pi g\pi^{-1}$ leaves all instruction permutations in $A_5$ and makes the product of the entire program $\mathrm{id}$ on rejection and $\sigma$ on acceptance. This transformation can be performed by a finite fixed table and preserves uniformity.

By Lemma 3, fix for each $g\in A_5$ a length-ten word $\chi(g)\in\{0,1\}^{10}$ over $P,Q$ that realizes that permutation. Replace instruction $k$, namely $(j_k,U_k,V_k)$, with $\chi(U_k)$ if $x_{j_k}=0$ and $\chi(V_k)$ if it is 1.

At each corresponding position of the two words, the output is one of the constants 0 and 1, $x_{j_k}$, or $\neg x_{j_k}$. The literal or constant to output is determined in DLOGTIME from the instruction index and the position in the word. The instruction index and within-word position are given by the quotient and remainder, respectively, upon division by 10, and the conversion from permutations to words is a finite fixed table. Thus the map to the polynomial-length word $w(x)$ obtained by concatenating these words is a DLOGTIME-uniform projection.

Executing $w(x)$ from initial state 0 gives terminal state 0 on rejection and $\sigma(0)=1$ on acceptance, so

\[
x\in L\quad\Longleftrightarrow\quad w(x)\in\mathcal L_{P,Q}.
\]

For the empty input, one can choose a fixed accepting or rejecting word according to whether it belongs to the language. Hardness follows. The language $\mathcal L_{P,Q}$ itself can be decided in DLOGTIME-uniform $\mathrm{NC}^1$ by composing the fixed-size permutations in a balanced binary tree and testing membership of the final state in the accepting set.
\end{proof}

The five-state automaton for this language is minimal because all states are reachable and any two distinct states can be mapped by an $A_5$ permutation to states inside and outside the accepting set, respectively. Therefore its syntactic monoid is isomorphic to the nonsolvable group $A_5$. This also agrees with the known uniform $\mathrm{NC}^1$-completeness of regular languages with nonsolvable group syntactic monoids (Dawar and Evans \cite[Section~1, p.~26:2]{ref11}).

\subsection{Reduction to a Collatz orbit}\label{sec:7.2}

Let the input word be $w=w_0\cdots w_{h-1}$. For $h\ge1$, set $D=2^{95},\ a=3^{56},\ M=95h,\ q=M+3,\ A=a^h$. Let $r_b,c_b$ ($b\in\{0,1\}$) denote the constants for $P,Q$ in Section 3.2. Expanding the composition (4) gives

\begin{equation*}
K(w)=\sum_{j=0}^{h-1}D^j a^{h-1-j}(Dc_{w_j}-ar_{w_j})
\tag{6}
\end{equation*}

After concatenating the $h$ intervals of 95 steps each, the common component is $(A z_0+K(w))/D^h$.

For the reduction, take the initial value to be

\begin{equation*}
N(w)=2^q+
\bigl[-A^{-1}(K(w)-6D^h)\bigr]_{2^q}
\tag{7}
\end{equation*}

where $A^{-1}$ denotes the inverse modulo $2^q$. This expression prescribes the terminal common component to be $6\bmod8$. Applying the argument of Lemma 6 concerning integrality and positivity at intermediate boundaries to the fixed word $w$, and using the fact that the offset of initial state 0 is 0, yields

\begin{equation*}
T^M(N(w))\equiv6+S_{i(w)}\pmod8.
\tag{8}
\end{equation*}

Since the only odd offsets among the $S_i$ are $S_1,S_2$, the condition $T^M(N(w))\bmod2=1$ is equivalent to $w\in\mathcal L_{P,Q}$.

As $2^q\le N(w)<2^{q+1}$, the length of $\operatorname{bin}(N(w))$ is always $q+1=M+4$. Therefore

\[
w\longmapsto \operatorname{bin}(N(w))\#1^M
\]

satisfies the step bound $M\le|\operatorname{bin}(N(w))|$, and its output length is linear in $h$. The empty word is rejected and is mapped to the fixed rejecting input $\operatorname{bin}(2)\#1^0=\texttt{10\#}$. Equation (7) uses a residue representative for each input word. By choosing residue representatives coefficient by coefficient as in Section 6.1, the permutation process for the same words can also be realized with an integer-affine initial value.

\subsection{Uniformity of the reduction and the upper bound}\label{sec:7.3}

\begin{proof}[Proof of Theorem 3]
First we show that (6) and (7) can be computed in uniform $\mathrm{TC}^0$.

The powers of fixed constants $D^j,a^{h-1-j},a^h$ can be computed by iterated multiplication of polynomially many factors. Selecting $r_{w_j},c_{w_j}$ amounts to switching between fixed constants according to a single bit. Each power and term has bit length linear in $h$. Equation (6) can be computed by integer addition, subtraction, multiplication, and iterated addition of polynomially many integers.

Computing the inverse also reduces to iterated multiplication and iterated addition. Since $B=[1-A]_{2^q}$ is even and $B^q\equiv0\pmod{2^q}$,

\begin{equation*}
A^{-1}\equiv\sum_{j=0}^{q-1}B^j\pmod{2^q}
\tag{9}
\end{equation*}

Indeed, multiplying this sum by $A\equiv1-B$ gives $1-B^q\equiv1$. Each $B^j$ has at most $O(q^2)$ bits. The least nonnegative residue modulo $2^q$ can be computed by extracting the $q$ low-order bits. Negative terms can be represented modulo the same modulus. Iterated multiplication, iterated addition, addition, and subtraction can all be performed in DLOGTIME-uniform $\mathrm{TC}^0$ \cite{ref6}.

Each exponent and the number of operations are determined by the input length. For example, to compute $a^e$, use iterated multiplication of a polynomial-length sequence with $a$ at factor positions indexed by $k<e$ and 1 at the remaining positions. The same method gives $B^e$. The input lengths of the arithmetic circuits can be padded with zeros up to a common polynomial bound. These index comparisons, bit-position correspondences, and output concatenations are definable in first-order logic with arithmetic predicates and hence can be performed in uniform $\mathrm{AC}^0$ \cite{ref5}. The terms in (6) and (9) are computed in parallel, and (7) is obtained by composing a constant number of layers of uniform $\mathrm{TC}^0$ arithmetic circuits. The most significant bit in (7) is 1, and the output length and separator position depend only on the input length. Thus the reduction is a DLOGTIME-uniform $\mathrm{TC}^0$ many-one reduction. Lemma 7 and composition of the reductions imply $\mathrm{NC}^1$-hardness of $\mathcal P_T$.

For the upper bound, check the input syntax and $0\le t\le|\operatorname{bin}(N)|$, then apply $T$ exactly $t$ times. Since $T(z)\le2z$ on positive integers, the bit length of the integer at each time is at most the initial length plus $t$. Each iteration can be performed in polynomial time, and $t$ is at most the input length. Thus $\mathcal P_T\in\mathrm P$.
\end{proof}

The operations of the reduction belong to $\mathrm{TC}^0$. Hence, if $\mathcal P_T$ belongs to uniform $\mathrm{TC}^0$, it follows that uniform $\mathrm{NC}^1=\mathrm{TC}^0$. This result alone yields no unconditional lower bound against $\mathrm{AC}^0$ or $\mathrm{TC}^0$ for $\mathcal P_T$.

\section{Size of the construction, properties of the encoding, and open problems}\label{sec:8}

\subsection{Circuit size and number of steps}\label{sec:8.1}

For a designated output of depth $d$, Corollary 1 gives readout within $950\cdot4^d$ steps. The output-only construction in the accompanying code appends a three-step reset interval, giving a bound of $950\cdot4^d+3$ steps. The construction of Theorem 1, which handles all vertices and wires, uses $O((n+s)4^d)$ steps, and the initial value has bit length $M+O(\log(n+2))$.

For families of logarithmic-depth, polynomial-size circuits, both the number of steps and the bit length of the initial value are therefore polynomial in the number of inputs. For general deep circuits they may be exponential in depth.

If only parity readouts of all vertices are required, the simpler construction that executes the instruction sequence of Lemma 4 and resets for each vertex has the same asymptotic upper bound. The additional properties of Theorem 1 are that both NAND inputs are placed in the two low-order bits and evaluated in the subsequent fixed interval, and that one input can be retained and passed to another destination. This makes the transfer of Boolean values along wires observable on the orbit.

\subsection{Carries in integer-affine encoding}\label{sec:8.2}

Given coefficients $A_i$ of polynomial bit length, computing $N(x)$ from the input consists of bit-controlled selection and iterated addition and can therefore be realized in $\mathrm{TC}^0$. The uniformity of coefficient generation must be analyzed separately. Section 7 provides a uniformly computable reduction starting from a fixed regular language over a binary alphabet.

The distinction between being affine over the integers and being bitwise affine over $\mathrm{GF}(2)$ also appears in the actual construction. Converting the four-input, four-gate circuit of Section 9 using the output-only setting gives a total of 38,003 steps and a maximum initial-value bit length of 38,005. Expanding each bit of the initial value in algebraic normal form as a Boolean function of four inputs yields 8,858 bits of degree 4 and 11,339 bits of degree 3. Section 10.4 gives the verification method. These degrees indicate nonlinearity in the bit representation arising from carries, but do not by themselves establish a computational complexity lower bound for encoding.

\subsection{Open problems}\label{sec:8.3}

\textbf{Carry-free encoding.} Can Theorem 1 or Theorem 2 be realized under the constraint that the positions of the set bits in the binary representations of the coefficients, including $A_0$, are pairwise disjoint? In this case, each bit of the initial value would be a constant or a copy of an input bit. If polynomial numbers of steps and bits can be retained under this constraint, and the coefficients, readout times, and output representation can be constructed uniformly as a function of input length, this would open a path to establishing $\mathrm{NC}^1$-hardness of bounded prediction via projections or uniform $\mathrm{AC}^0$ many-one reductions.

Such an $\mathrm{AC}^0$ reduction would unconditionally imply $\mathcal P_T\notin\mathrm{AC}^0[p_1]$ for every prime $p_1$. Indeed, choose a prime $p_2$ distinct from $p_1$. Then $\mathrm{MOD}_{p_2}$ belongs to uniform $\mathrm{NC}^1$, and the Razborov--Smolensky lower bound \cite{ref12,ref13} gives $\mathrm{MOD}_{p_2}\notin\mathrm{AC}^0[p_1]$. If $\mathcal P_T$ belonged to $\mathrm{AC}^0[p_1]$, composing it with the $\mathrm{AC}^0$ reduction would compute $\mathrm{MOD}_{p_2}$ in the same class, a contradiction. In particular, we would obtain $\mathcal P_T\notin\mathrm{AC}^0$. These would be unconditional lower bounds for the prediction problem on binary-encoded integers considered in this paper.

\textbf{Retention of intermediate values and polynomial step counts.} Can fan-out and merging without recomputation, as in Section 9, be realized efficiently for intermediate values in arbitrary circuits? Simulating arbitrary polynomial-size circuits with polynomial numbers of steps and polynomial-bit-length initial values, together with computing the initial value by a suitable weak uniform reduction, would lead to $\mathrm P$-hardness of bounded prediction. The current exponential upper bound does not establish this conclusion.

Our construction concerns finite computations of predetermined length. By Corollary 2, each input is represented by an entire residue class modulo a power of two fixed in advance by the circuit or program ($2^M$ in Theorem 1 and $2^{M+3}$ in Theorem 2). This property is tied to the finite horizon: by Lemma 1, $T^m(N+2^m u)\equiv T^m(N)+u\pmod2$, so the parity at step $m$ is not constant on a residue class modulo $2^m$. Whether sequential circuits can be simulated by the ordinary map over unboundedly many clock cycles, and whether autonomously growing memory can be constructed, are not addressed here. If the Collatz conjecture is true, the constructed initial values eventually reach 1 after the computation is complete; this is compatible with our theorems.

\section{An example circuit with fan-out and merging}\label{sec:9}

\subsection{A 55-step orbit and the computation of XOR}\label{sec:9.1}

Consider the following four-gate circuit with four inputs $a,b,x,y$.

\[
g=a\uparrow b,\qquad p=g\uparrow x,\qquad
q=g\uparrow y,\qquad h=p\uparrow q.
\]

Take the initial value to be

\[
\begin{aligned}
N={}&32258925400145996+a-2b\\
&+35152010260233984x+3498022392299520y
\end{aligned}
\]

In this particular example, one coefficient is negative, but $N$ is always positive. Write $z_j=T^j(N)$.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{rll}
\toprule
Shortcut steps $j$ & Readout on the orbit & Corresponding Boolean value \\
\midrule
0 & $z_0\bmod4=a+2b$ & Both initial inputs \\
7 & $z_7\bmod4=g+2x$ & Both inputs of $p$ \\
14 & $z_{14}\bmod2=p$ & Result of one branch \\
18 & $z_{18}\bmod4=y+2g$ & Both inputs of $q$ \\
30 & $z_{30}\bmod2=q$ & Result of the other branch \\
50 & $z_{50}\bmod4=p+2q$ & Merging of both results \\
55 & $z_{55}\bmod2=h$ & Final output \\
\bottomrule
\end{tabular}
\end{center}

With the connections $x=a,\ y=b$, the result is $h=a\mathbin{\mathrm{XOR}}b$. The following table verifies the output. The significance of the preceding table is the structure in which the same signal $g$ is passed along two paths and the computation results from both paths are merged.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{rrrrr}
\toprule
$a$ & $b$ & $N$ & $T^{55}(N)$ & Parity \\
\midrule
0 & 0 & 32258925400145996 & 184347722387098 & 0 \\
0 & 1 & 35756947792445514 & 68112538398671 & 1 \\
1 & 0 & 67410935660379981 & 42803149477501 & 1 \\
1 & 1 & 70908958052679499 & 405218238106420 & 0 \\
\bottomrule
\end{tabular}
\end{center}

To make the coefficients nonnegative, take $N_+=N+2^{56}b$. By Lemma 1, the difference between the integers along the two orbits up to step 55 is a multiple of $2^{56-j}$ at time $j$. Hence all readout equalities in the first table hold for $N_+$ as well. The integers in the second table change in the rows with $b=1$. If $k$ is the number of odd steps in 55 steps, the terminal value increases by $2\cdot3^k$. The table reports the original initial values used by the accompanying code.

\subsection{Retention of intermediate values during fan-out}\label{sec:9.2}

The equalities in Section 9.1 can be verified by direct computation over all 16 inputs. To demonstrate retention of intermediate values, decompose each interval into a common component and signal offsets. Each row of the following table asserts that, for every nonnegative integer $u$,

\[
T^m(2^m u+r+s)=3^k u+c+s'
\]

where $k$ denotes the number of odd steps within the interval. Verification follows from finite computation at $u=0$ and Lemma 1.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lllll}
\toprule
Interval & $m,k$ & $r$ & $c$ & \shortstack[l]{Input offset $s$\\to output offset $s'$} \\
\midrule
0--7 & 7, 3 & $76+a-2b$ & $16$ & $0\to g$ \\
7--18 & 11, 6 & $656+586x$ & $236+203x$ & $g\to s_1$ \\
18--34 & 16, 8 & $6838+17589y$ & $682+1764y$ & $s_1\to s_2$ \\
34--50 & 16, 10 & 2681 & 2420 & $s_2\to s_3$ \\
\bottomrule
\end{tabular}
\end{center}

\begin{itemize}
\item The values of $s_1$ are $0,4,6$ for $(g,p)=(1,1),(1,0),(0,1)$, respectively. At this point both $g$ and $p$ can be distinguished.
\item In the order $s_1=0,4,6$, the values of $s_2$ are $3,6,4$ if $y=0$, and $1,0,4$ if $y=1$. Both $p,q$ are determined at this point.
\item In the order $s_2=3,6,4,1,0$, the corresponding offsets are $s_3=3,2,3,9,0$. Equivalently, in the order $p+2q=0,1,2,3$, they are $s_3=0,9,2,3$.

\end{itemize}
Solving the congruences for the rows in reverse order so that the common component at time 50 is $8\bmod64$ gives the above $N$. Specifically, if the subsequent common component is $w\bmod 2^d$, take $u\equiv(w-c)3^{-k}\pmod{2^d}$ and set the preceding common component to $2^m u+r\bmod 2^{d+m}$. The values of $T^5(8+s_3)$ in order are $1,5,1,10$, so their parities give NAND. Even after adding the actual high-order component, the difference after five steps is even. The first seven steps aggregate $a,b$ into $g$, and $a,b$ no longer appear in subsequent common components. Thus, in this example, $g$ can be retained and used at two subsequent gates.

To verify the constants for each interval, it suffices to check, on orbits for finitely many inputs and offsets, that the odd-step counts agree and that the differences of terminal values give the specified offsets. As in Section 3.3, a search can enumerate candidate interval lengths and input-dependent starting constants, retaining output offsets that distinguish intermediate values. The specific final initial value is obtained by backward composition of the congruences above.

\subsection{Concatenation with subsequent intervals}\label{sec:9.3}

Extending the final five steps to nine gives

\[
T^9(512u+456+s_3)=81u+73+h
\]

All four cases have four odd steps. Taking the common component at time 50 to be $968\bmod 1024$ gives parity $h$ at time 59. One example of an initial value is

\[
392546895589785676+a-2b+755727950639513344x+75555616430227456y.
\]

By changing the congruences for the common component to accommodate subsequent requirements, the offset $h$ at time 59 can be passed to the next interval.

Adding $2^{60}b$ to the initial value of the 59-step version preserves the residues at all designated times for every input and makes all coefficients nonnegative.

For the 16 inputs of the 55-step version, the odd-step counts are 28 (six cases), 29 (three cases), or 30 (seven cases). The time under the ordinary Collatz map corresponding to shortcut step 55 is therefore 83, 84, or 85. In the 59-step version, the odd-step count is 31 for all 16 inputs, so the final readout time under the ordinary map can be fixed at 90. Neither version reaches 1 during computation for any of the 16 inputs.

\section{Reproduction and scope of verification}\label{sec:10}

The accompanying Python program and Lean project are available at\\
\url{https://github.com/cozyupk/collatz-circuits/tree/v1.0/110_gates_r1} (tag v1.0).

\subsection{Verification of finite certificates and orbits}\label{sec:10.1}

The accompanying \href{https://github.com/cozyupk/collatz-circuits/blob/v1.0/110_gates_r1/collatz_circuits.py}{\texttt{collatz\_circuits.py}} uses only the standard library of Python 3.10 or later. Verification uses \texttt{assert} statements, so optimization must be disabled.

\begin{Verbatim}[fontsize=\small]
python3 collatz_circuits.py
\end{Verbatim}

This execution checks the ten 95-step cases, all 60 permutations obtained from length-ten words, commutators for all 24 five-cycles, the identities for NAND, retention and reset, all 16 inputs of the directly wired 55-step and 59-step examples, and several circuits. The same self-test includes checks of the instruction boundaries in Theorem 2, the reduction in Theorem 3, and the algebraic normal form of the initial value. The reference computation of Boolean circuit values is independent of compilation and orbit execution.

Run the following command to perform the short-interval search and reconstruct the 95-step certificates in Section 3.3.

\begin{Verbatim}[fontsize=\small]
python3 collatz_circuits.py --search-certificates
\end{Verbatim}

We verified that this search enumerates 1, 4, 19, and 76 interval sequences at step counts 24, 47, 71, and 95, respectively, and outputs four certificates inducing even permutations. Finally, the two certificates selected by the length-ten word condition are checked against the numerical values in Section 3.2.

\subsection{Example of compiling a circuit description}\label{sec:10.2}

Input vertices are numbered starting from 0. Subsequent numbers are assigned to NAND gates in order. Each pair specifies two vertex numbers defined before that gate.

\begin{Verbatim}[fontsize=\small]
from collatz_circuits import compile_circuit, step

# From inputs 0 and 1, construct 2=g, 3=p, 4=q, 5=h in order
gates = [(0,1), (0,2), (1,2), (3,4)]
program = compile_circuit(2, gates, outputs=[5])
print(program.node_times)
print(program.standard_node_times)

# Supply an actual input for the first time here
z = program.seed([1,0])
for _ in range(program.out_times[0]):
    z = step(z)
print(z % 2)  # 1
\end{Verbatim}

{\raggedright
With these default settings, the shortcut readout times for the vertices are $(950,8587,15262,19087,35265,45723)$ in order. Under the ordinary map the times are $(1510,13642,24247,30322,56031,72652)$. We verified all four XOR input assignments under both maps. The specialized construction in Section 9 allows the output to be observed in 55 steps.\par
}

\begin{itemize}
\item \texttt{program.coefficients} is the sequence of coefficients starting with the constant term. \texttt{program.seed} sums the corresponding coefficients.
\item \texttt{program.run(bits, plain=True)} executes $T$ one step at a time. The default accelerated version groups iterations in batches of 12 using Lemma 1 and returns to single steps near observation times.
\item Each row of \texttt{program.events} records the starting time, the vertex whose input value is retained, the other input vertex, the destination gate, whether retention is enabled, and whether the interval was constructed while traversing destinations.
\item With \texttt{route=False} in \texttt{compile\_circuit}, only the designated output is computed using Section 4. The times for vertices that are not evaluated are $-$1.
\item Because the implementation expands the resulting instruction sequence, the resources required for execution depend on the length of the expanded sequence.

\end{itemize}
The same computation can be run from the command line. Adding \verb|"hex": true| to the argument outputs the initial value and coefficients in hexadecimal.

\begin{Verbatim}[fontsize={\fontsize{7}{9}\selectfont}]
python3 collatz_circuits.py '{"inputs":2,"gates":[[0,1],[0,2],[1,2],[3,4]],"outputs":[5],"bits":[1,0],"plain":true}'
\end{Verbatim}

\subsection{Verification of branching programs and the reduction to bounded prediction}\label{sec:10.3}

The self-test in the accompanying code executes the reduction based on (6)--(9) in Section 7 on words over the generators and compares it with initial values obtained using the coefficient-wise congruences of Lemma 6. The following function can also be run separately.

\begin{Verbatim}[fontsize=\small]
from collatz_circuits import check_prediction_reduction, prediction_seed

N, t = prediction_seed((0, 1, 0))
assert t == 285 and N.bit_length() == t+4
assert prediction_seed(()) == (2, 0)
check_prediction_reduction()
\end{Verbatim}

Setting $p=3,\rho=6$ to prescribe the terminal residue, the test checks residues every 95 steps from all five initial states for all 510 words of lengths 1--8, using both the initial value of (7) and the integer-affine initial value. The integer values every 151 steps under the ordinary map are also checked. In total, the test compares 5,100 orbits across the 510 words, two initial-value constructions, and five initial states.

For Theorem 2, convert the following two-input, three-instruction branching program into a sequence of 30 generator selections. In the accompanying code, input indices start at 0.

\begin{Verbatim}[fontsize=\small]
from itertools import product
from collatz_circuits import (
    compile_permutation_program, check_permutation_trace,
)

instructions = [
    (0, (0,1,2,3,4), (1,2,3,4,0)),
    (1, (2,0,1,3,4), (1,4,3,0,2)),
    (0, (4,3,1,0,2), (0,1,2,3,4)),
]
for initial in range(5):
    coefficients, m = compile_permutation_program(2, instructions, initial)
    assert m == 950*3
    for bits in product((0,1), repeat=2):
        seed = coefficients[0]+sum(c*b for c,b in zip(coefficients[1:],bits))
        chosen = [(g,h)[bits[j]] for j,g,h in instructions]
        check_permutation_trace(seed, chosen, initial, 950, 560)
\end{Verbatim}

We constructed initial values using (5) and verified the prescribed residues every 950 steps and equality with the integer values every 1510 steps under the ordinary map in all 20 cases formed by the four input assignments and five initial states. The same test is included in the self-test of the accompanying code. The assertions for arbitrary lengths follow from Lemma 6 and the proofs of Theorems 2 and 3.

\subsection{Verification of the algebraic degree of the input encoding}\label{sec:10.4}

The measurements in Section 8.2 use a circuit compiled with the output-only setting, numbering inputs as $a,b,x,y=0,1,2,3$ and gates as $g,p,q,h=4,5,6,7$.

Represent a four-bit input by a set $I\subseteq\{0,1,2,3\}$ and let $b_j(I)$ denote bit $j$ of the initial integer. The coefficient of the monomial $\prod_{i\in J}x_i$ in algebraic normal form is $\bigoplus_{I\subseteq J}b_j(I)$. Count the largest degree among monomials with nonzero coefficients. The transformation can be performed in parallel for all bits as bitwise exclusive OR on the 16 initial integers.

\begin{Verbatim}[fontsize=\small]
from collatz_circuits import check_affine_degrees

check_affine_degrees()
\end{Verbatim}

Even for the same circuit, the bit sequence of the initial value and the distribution of its algebraic degrees may vary with the ordering of the left and right NAND input terminals and the choice of instruction sequences. These are finite implementation checks.

\subsection{Lean 4 formal verification}\label{sec:10.5}

The \href{https://github.com/cozyupk/collatz-circuits/blob/v1.0/110_gates_r1/Lean/README.md}{accompanying Lean 4 project}\footnote{\url{https://github.com/cozyupk/collatz-circuits/blob/v1.0/110_gates_r1/Lean/README.md}.} verifies Theorem 1 against independent circuit evaluation, gate inputs and depth, using an observation interval for each vertex and each wire with a reset at its end and $\delta$=13 for every wire. The direct-transfer construction in Section 5.3, Step 3 remains outside the formalization. It also verifies Theorem 2, Corollaries 1 and 2 and the arithmetic reduction in Section 7, including the equality of the initial value with equations (6), (7) and (9) for nonempty words. Executable affine coefficient constructions for Theorems 1 and 2 and Corollary 1 are verified, including the computed vertex readout times and wire observation times in the reset-terminated schedule of Theorem 1. The formalization of Corollary 2 proves that all specified readouts hold throughout the respective residue classes, that distinct circuit inputs give distinct residue classes, and that, in Theorem 2, under the assumption $N'\equiv N(x)\pmod{2^M}$, the final readout modulo 8 holds if and only if $N'\equiv N(x)\pmod{2^{M+3}}$. The uniform complexity-class definitions and results in Lemma 7 and Theorem 3, the full certificate search and the correctness of the accompanying Python implementation remain outside the formalization.

\section{Conclusion}\label{sec:11}

We have shown that the computation of an arbitrary finite combinational logic circuit can be embedded in a single positive-integer Collatz orbit for each input. Under the ordinary $3n+1$ map, the value at each vertex can be read from parity at a fixed time. Under the shortcut map, both NAND inputs can be merged, one input retained, and wire transfers observed. The construction enabling these properties is based on the realization of width-five even-permutation branching programs through two 95-step numerical certificates and the composition of congruences. Using this construction in a uniform reduction from a fixed regular language, we established $\mathrm{NC}^1$-hardness of bounded parity prediction on binary-encoded positive integers under uniform $\mathrm{TC}^0$ many-one reductions. Eliminating carries in the encoding and simulating general circuits in polynomially many steps remain directions for obtaining tighter complexity bounds.

\section*{AI involvement, author contributions, and verification status}

\textbf{Generative AI involvement.} The work was carried out primarily with two OpenAI models, GPT 6.3 Astra and GPT 6.2 Sol, accessed through ChatGPT and Codex, under the direction of the human author. GPT 6.3 Astra was used for exploration of the research problem, the mathematical constructions and proofs, and the Python program. GPT 6.2 Sol was used for the Lean formalization, the writing of the manuscript and its Japanese translation, and review. Claude Opus 5.5 (Anthropic), accessed through Claude Code, was used for multiple rounds of review of the manuscript and the Lean formalization, including suggested revisions, for proofs of some Lean lemmas (\texttt{vertex\_formula\_eval}, \texttt{wires\_indep}, \texttt{K\_closed\_form}, and \texttt{predictionSeed\_eq\_series}), for independent numerical cross-checks between Lean and Python, and for verification of the bibliographic details of the references.

\textbf{Human author contributions and responsibility.} Koji KIKUCHI provided instructions to the generative AI systems, directed the research as a whole, and checked the results of program execution. The human author assumes ultimate responsibility for the content and claims of this manuscript.

\textbf{Peer review status.} The manuscript has undergone multiple rounds of review by generative AI systems and has been revised in response to their feedback. It has not yet undergone independent peer review by a human third party.

\textbf{Verification status.} Section 10 documents numerical and implementation checks performed using the accompanying Python program. Section 10.5 describes the scope of the accompanying \href{https://github.com/cozyupk/collatz-circuits/blob/v1.0/110_gates_r1/Lean/README.md}{Lean 4 formalization}.

\textbf{Prior announcement.} An informal Japanese account of the construction behind Theorem 1 was posted by the author on Qiita on January 3, 2027 \cite{ref17}. It presents the same basic construction with a proof sketch and a Python program, and was written before the Lean formalization. It does not include the $\mathrm{NC}^1$-hardness result (Theorem 3), and the readout times and initial-value size in its worked example were produced by an earlier version of the program. This manuscript supersedes it.

\end{document}